\documentclass[11pt,letterpaper,twoside]{article}
\newcommand*{\ThesisAuthor}{GPT 6.3 Astra}
\newcommand*{\ThesisInstitution}{}
\newcommand*{\ThesisDegree}{}
\newcommand*{\ThesisSupervisor}{}
\newcommand*{\ThesisDate}{December 2026}
\newcommand*{\ThesisTitle}{Primes with one omitted digit in base nine}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.70in,textheight=8.52in,top=1.23in,
            hcentering,headheight=15pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage[leqno]{amsmath}
\usepackage{amssymb,amsthm,booktabs,fancyhdr,tikz}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={\ThesisTitle},pdfauthor={\ThesisAuthor},
 pdfsubject={Research thesis draft on the seven interior digits},
 pdfkeywords={prime numbers, restricted digits, base 9, bilinear sums}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {3ex \@plus .6ex \@minus .5ex}{1.25ex \@plus .2ex}%
 {\centering\normalfont\small\MakeUppercase}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2ex \@plus .4ex \@minus .2ex}{-.57em}%
 {\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\numberwithin{equation}{section}
\newtheorem{mainthm}{Proposed Theorem}[section]
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\mi}{\mathcal M^{\mathrm c}}
\newcommand{\U}{\mathcal U}
\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\mathcal H}
\newcommand{\T}{\mathcal T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\optline}[2]{\ifx#1\empty\else #2#1\par\vskip4pt\fi}
\newcommand{\blocktitle}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{2mm}
{\large\bfseries\MakeUppercase{\ThesisTitle}\par}
\vspace{12pt}
{\small\optline{\ThesisAuthor}{}\optline{\ThesisInstitution}{}
 \optline{\ThesisDegree}{}\optline{\ThesisSupervisor}{Supervisor\quad}}
{\footnotesize RESEARCH THESIS DRAFT\qquad\MakeUppercase{\ThesisDate}\par}
\end{center}
\vspace{4pt}
\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em
 \topsep=5pt\parsep=0pt\itemsep=0pt}
\item[]\small
\noindent{\footnotesize ABSTRACT.}\enspace
Let \(a_0\) be one of \(1,2,\ldots,7\). We give a proposed proof of an
asymptotic formula for the number of primes below \(9^k\) whose base-nine
expansion omits \(a_0\). The predicted leading coefficient is \(9/8\)
when \(3\mid a_0\) and \(15/16\) otherwise. The main difficulty is a
bilinear sum on the minor arcs. We sum over the frequencies attached to
a block of low digits, varying the length of the block with the quality
of a rational approximation. A count of pairs of nearby frequencies
then requires only the first and second absolute moments of the digital
Fourier transform. We give integer certificates for the numerical
estimates and two counts of the primes through \(9^8\).
\end{list}

\section{Introduction}\label{sec:intro}

Let \(a_0\in\{1,\ldots,7\}\) be fixed. We write
\(\mathcal D=\{0,1,\ldots,8\}\setminus\{a_0\}\) and, for \(X=9^k\), put
\[
 \A(X)=\left\{\sum_{j=0}^{k-1}n_j9^j\ \bigg|\ n_j\in\mathcal D\right\},
 \qquad \pi_{a_0}(X)=\#\{p\in\A(X)\mid p\ \text{prime}\}.
\]
The digit \(0\) is available, so we may prefix any number of zeroes to
a shorter expansion. In particular, \(\#\A(X)=8^k=X^c\), where
\(c=\log 8/\log 9=0.9463946\ldots\). Our question is whether this set
of density \((8/9)^k\) contains primes of unbounded length.

Maynard \cite[Theorem~1.1]{May} proved the corresponding order of
magnitude in base ten. Karwatowski \cite[Theorem~1]{Nine} treated
the two endpoint digits \(0\) and \(8\) in base nine. His work on
bases \(b\ge10\) is described in \cite{Diss,General}. There is a quantitative
reason why the endpoint argument is difficult to extend. For the
interior digits, the digital Fourier transform has a larger moment of
order \(3/2\). Section~\ref{sec:checks} shows that the exponent
\(0.153\) suffices for digit \(4\) and fails for all six other
interior digits.

A lower bound for the number of squarefree integers in \(\A(X)\)
with at most two prime factors could come entirely from products of
two distinct primes. To isolate primes we work directly with the
von Mangoldt function \(\Lambda\).

A symmetry reduces the Fourier calculations to four cases. Complementing
each digit sends \(n\) to \(X-1-n\) and \(a_0\) to \(8-a_0\). This
preserves the absolute value of the Fourier transform. It can change
both primality and the last-digit correction. For instance,
\((18)_9=17\) goes to \((70)_9=63\), and the omissions \(2\) and \(6\)
remove different numbers of residues coprime to \(3\).

The endpoint polynomials are a geometric sum and its shift. An interior
omission breaks that sum into two pieces. Our aim is to find one
bilinear estimate strong enough for the largest of the four first
moments while retaining the correct local factor for each digit.

\newpage
\begin{mainthm}\label{thm:main}
Fix \(a_0\in\{1,\ldots,7\}\). For every \(A>0\), as \(X=9^k\) tends
to infinity, the proposed formulae are
\begin{align}
 \sum_{\substack{n\in\A(X)\\n>0}}\Lambda(n)
  &=\kappa_{a_0}\,8^k+O_A\left(\frac{8^k}{(\log X)^A}\right),
       \label{eq:mangoldt}\\
 \pi_{a_0}(X)&=\kappa_{a_0}\frac{8^k}{\log X}
         +O\left(\frac{8^k}{(\log X)^2}\right), \label{eq:prime}
\end{align}
where
\begin{equation}\label{eq:kappa}
 \kappa_{a_0}=
 \begin{cases}
  15/16 &\mathrm{if}\ a_0\in\{1,2,4,5,7\},\\
  9/8   &\mathrm{if}\ a_0\in\{3,6\}.
 \end{cases}
\end{equation}
In particular, there would be infinitely many primes for each of
the seven omissions separately.
\end{mainthm}

One can predict the constant by looking at the last digit. Exactly six
of the nine residues modulo \(9\) are coprime to \(3\). Write
\(h_0=\#\{d\in\mathcal D\mid 3\nmid d\}\). The proportion of admissible
integers coprime to \(3\) is \(h_0/8\), so the expected correction is
\((h_0/8)/(2/3)=3h_0/16\). The major arcs give this same factor.

\blocktitle{Status of the argument}
This is a research draft for independent mathematical review.
The step to scrutinise is the uniform Type~II estimate in
Sections~\ref{sec:bottom}--\ref{sec:finish}. The computations in
Section~\ref{sec:checks} certify numerical inputs and finite examples.
The inference to arbitrarily large \(k\) rests on the analytic argument.

\section{Outline of the method}\label{sec:outline}

The Fourier expansion of the indicator of \(\A(X)\) converts
\eqref{eq:mangoldt} into a sum over \(h\bmod X\). Near fractions of
small denominator the prime number theorem in progressions suffices.
On the remaining frequencies Vaughan's identity gives two problems.
In the first we can sum a geometric progression. In the second we
have arbitrary bounded coefficients on both variables \(n,m\), with
\(n\le N\), \(m\ll M\) and \(NM=X\). We take \(N\ge\sqrt X\).

If we take absolute values in the Fourier variable immediately, we
lose a useful congruence. Instead write \(X=BY\) with \(B\) a power
of \(9\), and sum first over \(h=a+tY\), \(0\le t<B\). Orthogonality
selects the low digits of \(nm\). After Cauchy--Schwarz the two copies
of \(n\) satisfy \(n\equiv n'\pmod B\). This low-digit summation is
motivated by Wang and Wang \cite[Lemmas~5.2 and 5.3]{WW}. We give
the derivation here and use no prime-counting assertion from that
preprint.

To see what remains, put \(v=(n-n')/B\). The relevant phase is
\[
 \frac{na-n'a'}{X}=\frac{n(a-a')}{X}+\frac{va'}{Y}.
\]
For widely spaced \(a,a'\), varying \(n\) gives enough cancellation.
For nearby \(a,a'\), a large contribution forces \(va'/Y\) to be close
to an integer. This is rare unless \(a'/Y\) is well approximated by
a fraction of small denominator.

The choice of \(B\) now matters twice. A long block reduces the total
Fourier mass, whereas a short block leaves more choices for \(v\).
We sort \(h\) according to the first block length at which its projection
has a good rational approximation. At the preceding length the
projection still avoids such approximations, and the mass is bounded
by lifting the projection at the next length. This gives both estimates
on the same set of frequencies. The two ends of the range are treated
separately.

\section{Notation}\label{sec:notation}

We write \(X=9^k\), \(L=\log X\), \(c=\log_9 8\) and
\(\delta=1-c\). We fix the parameters
\begin{equation}\label{eq:params}
 \beta=0.365,\qquad \Delta=0.054,\qquad u=0.317.
\end{equation}
We have \(\delta<\Delta\) since \(8^{500}>9^{473}\). All finite
decimals in exponent inequalities denote exact rational numbers.

Write \(e(t)=\exp(2\pi i t)\), \(\norm{t}=\min_{j\in\Z}|t-j|\), and
\([v]_B\) for the representative of \(v\bmod B\) in \([0,B)\).
A sum over residues uses these representatives. We reserve \(p\) for
a prime when it occurs in a prime count. The symbols \(\mu,\varphi,\tau\)
denote the M\"obius, Euler and divisor functions, respectively. We write
\(f\ll g\) if \(|f|\le C_1 g\) for a constant \(C_1\), and \(f\asymp g\)
if both \(f\ll g\) and \(g\ll f\) hold for nonnegative quantities.

For a power \(Z=9^j\), including \(Z=1\), define
\begin{align}
 S_Z(t)&=\sum_{n\in\A(Z)}e(nt),\qquad
 s_Z(t)=Z^{-c}S_Z(t),\qquad F_Z(t)=|s_Z(t)|, \label{eq:S}\\
 f(t)&=\frac18\left|\sum_{d\in\mathcal D}e(dt)\right|,
 \qquad F_Z(t)=\prod_{i=0}^{j-1}f(9^it).\label{eq:mask}
\end{align}
For powers \(U,V\) of \(9\) we have the exact identities
\begin{equation}\label{eq:factor}
 s_{UV}(t)=s_U(t)s_V(Ut),\qquad F_{UV}(t)=F_U(t)F_V(Ut).
\end{equation}
We use the convention \(\A(1)=\{0\}\). All factors in the product
for \(F_Z\) lie in \([0,1]\). Since \(\mathcal D\) contains two
consecutive integers, \(f(t)=1\) only when \(t\in\Z\).

Put \(S_\Lambda(t)=\sum_{1\le n<X}\Lambda(n)e(nt)\). Orthogonality
of the characters modulo \(X\) gives
\begin{equation}\label{eq:fourier}
 \frac{1}{X^c}\sum_{\substack{n\in\A(X)\\n>0}}\Lambda(n)
 =\frac1X\sum_{0\le h<X}s_X(h/X)S_\Lambda(-h/X).
\end{equation}
For a sufficiently large fixed \(C>0\), put \(P=L^C\). The major arcs
\(\M\) consist of those \(0\le h<X\) satisfying
\begin{equation}\label{eq:arcs}
 \frac hX=\frac bq+\eta \pmod 1,\qquad
 (b,q)=1,\quad 1\le q\le P,\quad |\eta|\le P/X .
\end{equation}
The remaining residues form the minor arcs \(\mi\). When a bound
\(O_A(L^{-A})\) is sought on the minor arcs we take \(C\) sufficiently
large in terms of \(A\). All bounds are uniform over the seven omissions.

\section{Structure of the proof}\label{sec:structure}

We first reduce Proposed Theorem~\ref{thm:main} to three estimates.
We state them with the normalisation of \eqref{eq:fourier}.

\begin{prop}[Major arcs]\label{prop:major}
For all fixed \(A,C>0\) we have
\[
 \frac1X\sum_{h\in\M}s_X(h/X)S_\Lambda(-h/X)
  =\kappa_{a_0}+O_{A,C}(L^{-A}).
\]
\end{prop}

\begin{prop}[Type I]\label{prop:I}
For \(D_0\le X^{2u}\) and \(C\) sufficiently large in terms of \(A\),
\begin{equation}\label{eq:I}
 \frac1X\sum_{h\in\mi}F_X(h/X)
  \sum_{d\le D_0}\max_{0\le t\le X/d}
  \left|\sum_{1\le m\le t}e(-hdm/X)\right|\ll_A L^{-A}.
\end{equation}
\end{prop}

\begin{prop}[Type II]\label{prop:II}
Let \(X^{1/2}\le N\le X^{1-u}\) and \(M=X/N\). Suppose
\(|\alpha_n|,|\gamma_m|\le1\), and for every \(1\le n\le N\) let
\(I_n\subseteq[1,9M]\) be an interval of integers, possibly empty,
such that \(nm<X\) on \(I_n\). Put
\[
 T(h)=\sum_{1\le n\le N}\alpha_n\sum_{m\in I_n}\gamma_m e(-hnm/X).
\]
For \(C\) sufficiently large in terms of \(A\), uniformly in the
coefficients and intervals, we have
\begin{equation}\label{eq:II}
  \left|\frac1X\sum_{h\in\mi}s_X(h/X)T(h)\right|\ll_A L^{-A}.
\end{equation}
\end{prop}

The position of the absolute value in \eqref{eq:II} is important.
We shall use the phase of the digital sum before estimating the modulus.
In particular, Proposition~\ref{prop:II} makes no assertion about the
sum of \(F_X(h/X)|T(h)|\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 box/.style={draw,inner xsep=6pt,inner ysep=5pt,align=center}]
 \node[box] (A) at (0,0) {Proposed Theorem~\ref{thm:main}};
 \node[box] (B) at (-4.3,-1.4) {Major arcs\\Prop.~\ref{prop:major}};
 \node[box] (C) at (0,-1.4) {Type I\\Prop.~\ref{prop:I}};
 \node[box] (D) at (4.3,-1.4) {Type II\\Prop.~\ref{prop:II}};
 \node[box] (E) at (-4.3,-3.05) {Siegel--Walfisz\\and the last digit};
 \node[box] (F) at (0,-3.05) {Sampling near\\rational points};
 \node[box] (G) at (4.3,-3.05) {Projection and\\pair counting};
 \node[box] (H) at (2.15,-4.6) {Digital moments of orders \(1\) and \(2\)};
 \draw[->] (B)--(A); \draw[->] (C)--(A); \draw[->] (D)--(A);
 \draw[->] (E)--(B); \draw[->] (F)--(C); \draw[->] (G)--(D);
 \draw[->] (F)--(D); \draw[->] (H)--(F); \draw[->] (H)--(G);
\end{tikzpicture}

{\small Figure 1. Each arrow points to a result using the indicated input.}
\end{center}

\begin{proof}[Deduction of Proposed Theorem~\ref{thm:main} from the propositions]
For an arithmetic function \(g\) use the subscripts \(\le U\) and
\(>U\) to restrict its support. Let \(*\) denote Dirichlet convolution,
write \(\one(n)=1\) for all positive integers, and set \(U=X^u\).
Vaughan's identity in the form we need is
\begin{equation}\label{eq:vaughan}
 \Lambda=\Lambda_{\le U}+\mu_{\le U}*\log
  -(\mu_{\le U}*\Lambda_{\le U})*\one
  +\mu_{>U}*(\Lambda_{>U}*\one).
\end{equation}
Indeed \(\log=\Lambda*\one\), and \(\mu*\one\) is the convolution
identity. Combining the middle two terms verifies \eqref{eq:vaughan}.

Insert this identity into the minor arcs of \eqref{eq:fourier}.
Discrete Parseval and Cauchy--Schwarz bound the first contribution by
\[
 \left(\frac1X\sum_{0\le h<X}|s_X(h/X)|^2\right)^{1/2}
 \left(\sum_{n\le U}\Lambda(n)^2\right)^{1/2}
 \le (U/X^c)^{1/2} L .
\]
For the second term, remove the logarithm by partial summation at a
cost \(O(L)\) and use Proposition~\ref{prop:I}. In the third, the
first variable \(d\) is at most \(U^2=X^{0.634}\), and the modulus
of its coefficient is at most \(\sum_{l\mid d}\Lambda(l)=\log d\).
The same proposition again applies.

In the final convolution the variables \(r,m>U\) carry the coefficients
\[
       \mu(r)\qquad\text{and}\qquad
       \sum_{\substack{d\mid m\\d>U}}\Lambda(d)\le\log m
\]
respectively.
When both are at most \(\sqrt X\), take \(n=r\) and \(N=\sqrt X\).
Otherwise exactly one exceeds \(\sqrt X\). Take that variable as \(n\)
and subdivide downwards from \(X/U\) into ranges \(N/9<n\le N\),
truncating the last range at \(\sqrt X\). The other variable is at most
\(9X/N\), and its allowed values form an interval for fixed \(n\).
We implement the range of \(n\) by zero coefficients. Dividing the
logarithmically bounded sequence by \(L\) gives the hypotheses of
Proposition~\ref{prop:II}. There are \(O(L)\) ranges. Using \(A+4\)
in the two minor-arc estimates absorbs all losses. This proves
\eqref{eq:mangoldt} by Proposition~\ref{prop:major}.

Higher prime powers contribute \(O(\sqrt X L^2)\), so
\(\Theta_{a_0}(X)=\sum_{p\in\A(X)}\log p
=\kappa_{a_0}8^k+O(8^k/L)\). In particular,
\(\pi_{a_0}(9^j)\ll8^j/j\), by separating the primes up to \(3^j\)
and using \(\log p\ge j(\log9)/2\) for the rest. Since leading zeroes
are allowed, we have
\begin{align*}
 0\le\pi_{a_0}(X)\log X-\Theta_{a_0}(X)
 &=\sum_{p\in\A(X)}\log(X/p)\\
 &\le(\log9)\sum_{j=1}^k\pi_{a_0}(9^j)
 \ll\sum_{j=1}^k\frac{8^j}{j}\ll\frac{8^k}{k}.
\end{align*}
The last inequality follows by splitting at \(k/2\). Dividing by
\(\log X\) gives \eqref{eq:prime}.
\end{proof}

\section{The major arcs}\label{sec:major}

\begin{proof}[Proof of Proposition~\ref{prop:major}]
Distinct reduced fractions of denominator at most \(P\) are separated
by at least \(P^{-2}\) on the circle. Thus the centre in
\eqref{eq:arcs} is unique for large \(X\), and there are \(O(P^3)\)
major-arc frequencies in total.

Suppose first that \(q\) has a prime factor different from \(3\).
Then \(\norm{9^i b/q}\ge1/q\) for every \(i\). While this distance
is less than \(1/18\), multiplication by \(9\) multiplies it by \(9\).
Every block of \(\lceil\log_9 q\rceil+2\) consecutive indices
therefore contains a distance at least \(1/18\). For \(i<k/2\) the
displacement \(9^i|\eta|\le P/\sqrt X\) is \(o(1)\). Since
\(\max_{\norm{t}\ge1/36}f(t)<1\), the first half of the product in
\eqref{eq:mask} gives, for some \(c_1>0\),
\[
 F_X(h/X)\ll\exp\{-c_1\log X/\log(2P)\}.
\]
In this case even the bound \(|S_\Lambda|\le XL\) suffices after
summing over the frequencies.

Now \(q\) is a power of \(3\), possibly \(1\). It divides \(X\)
for large \(k\). Consequently \(\ell=X\eta\) is an integer, with
\(|\ell|\le P\). For \((r,q)=1\) we use Siegel--Walfisz in the form
\cite[Corollary~11.21]{MV}
\[
 \sum_{\substack{1\le n\le t\\n\equiv r\pmod q}}\Lambda(n)
 =\frac{t}{\varphi(q)}+O_{B_1,C}(XL^{-B_1})\qquad(0\le t\le X)
\]
for any fixed \(B_1>0\). The range \(t<\sqrt X\) follows trivially.
Partial summation costs \(O(1+|\ell|)\) and there are at most \(q\)
classes. For \(q>1\) the non-units carrying weight are powers of \(3\).
The integral \(\int_0^X e(-\ell t/X)\,\dd t\) is \(X\one_{\ell=0}\)
and the sum of \(e(-br/q)\) over units is \(\mu(q)\). Choosing \(B_1\)
sufficiently large absorbs the two losses and the endpoint at \(X\),
giving
\[
 S_\Lambda(-h/X)=X\one_{\ell=0}\frac{\mu(q)}{\varphi(q)}
                       +O_{A,C}(XL^{-A-3C-1}).
\]
Only \(q=1,3\) survive in the main term. For the last digit, \(8-h_0\)
of the eight choices are multiples of \(3\). Orthogonality modulo \(3\)
therefore gives
\[
 s_X(1/3)+s_X(2/3)=3(8-h_0)/8-1.
\]
It follows that the required main term is
\(1-\tfrac12\{3(8-h_0)/8-1\}=3h_0/16\), as in \eqref{eq:kappa}.
\end{proof}

\section{Moments of the digital sum}\label{sec:moments}

For \(0\le r<Z\) put
\[
 U_Z(r)=\sup_{0\le w\le1}F_Z((r+w)/Z).
\]
The separate suprema are useful because the fractional displacement
will depend on the cell. A bound for a single common displacement would
not by itself justify the sampling arguments below.

\begin{lem}[Cell bounds]\label{lem:moments}
Uniformly for powers \(Z\) of \(9\) we have
\begin{equation}\label{eq:moments}
 \sum_{r=0}^{Z-1}U_Z(r)\ll Z^\beta,\qquad
 \sum_{r=0}^{Z-1}U_Z(r)^2\ll Z^\Delta .
\end{equation}
\end{lem}

\begin{proof}
For the first estimate we use a finite comparison of inverse branches,
as in Maynard \cite[Lemma~10.2]{May}. For \(p>0\) set
\[
 (\T_p g)(x)=\sum_{i=0}^8 f((i+x)/9)^p g((i+x)/9).
\]
Then \(\T_p^j\one(x)=\sum_{r<Z}F_Z((r+x)/Z)^p\) for \(Z=9^j\).
Here \(\one\) denotes the constant function \(1\). Partition
\([0,1]\) into \(m_0=9^4\) equal cells, allowing endpoints in both
neighbouring cells. For branch \(i\) and starting cell \(s\), write
\(l=im_0+s\) and \(n_0=9m_0\). The image lies in
\([l/n_0,(l+1)/n_0]\), hence in cell \(\lfloor l/9\rfloor\).
Let \(w_l^+(p)\) bound \(f^p\) from above on this entire image. Define
\begin{equation}\label{eq:matrix}
 (R_p^+g)_s=\sum_{i=0}^8 w_{im_0+s}^+(p)\,
                        g_{\lfloor(im_0+s)/9\rfloor}.
\end{equation}
Section~\ref{sec:certificate} constructs a positive vector \(v\)
with \(R_1^+v\le\lambda v\) and \(\lambda<9^{0.365}\) for each
of the four distinct masks.

A path of \(j\) branches specifies a unique \(r\) and bounds the
corresponding product for every starting point in the initial cell.
For each \(r\), its maximum over all initial cells is bounded by the sum
of those cellwise bounds. Thus
\[
 \sum_{r<Z}U_Z(r)\le \sum_{s<m_0}((R_1^+)^j\one)_s
 \le \lambda^j\frac{\sum_s v_s}{\min_s v_s}\ll Z^\beta.
\]
For the second estimate put \(G=|s_Z|^2\). On an interval \(I\) of
length \(1/Z\) we have
\(\sup_I G\le Z\int_I G+\int_I|G'|\). Parseval gives
\(\int_0^1|s_Z|^2=Z^{-c}\) and
\(\int_0^1|s_Z'|^2\le (2\pi Z)^2Z^{-c}\). Hence
\[
 \sum_{r<Z}U_Z(r)^2
 \le Z^{1-c}+2\int_0^1 |s_Zs_Z'|
 \le (1+4\pi)Z^{1-c}\ll Z^\Delta .\qedhere
\]
\end{proof}

We next record a consequence which measures the total weight of pairs
of nearby frequencies. The dependence on the separation will be important in Section~\ref{sec:pairs}.

\begin{lem}[Nearby frequencies]\label{lem:near}
Let \(1\le D\ll Y\) and \(F(a)=F_Y(a/Y)\) for \(0\le a<Y\).
For any fixed \(c_2>0\) we have
\begin{equation}\label{eq:near}
 \sum_{\substack{0\le a,a'<Y\\ |a-a'|\le c_2D}}F(a)F(a')
       \ll_{c_2} Y^\Delta D^{2\beta-\Delta}.
\end{equation}
\end{lem}
\begin{proof}
Choose a power \(R\) of \(9\) dividing \(Y\), with \(R\asymp D\),
using \(R=Y\) if \(D>Y\). Write \(a=bR+r\), \(0\le r<R\). By
\eqref{eq:factor},
\[
 F(a)\le U_{Y/R}(b)\,F_R(r/R).
\]
Thus the sum \(W_b\) on the \(b\)-th block is
\(\ll R^\beta U_{Y/R}(b)\). Each block meets only \(O_{c_2}(1)\)
others under the restriction \(|a-a'|\le c_2D\). Using
\(2W_bW_{b'}\le W_b^2+W_{b'}^2\) and Lemma~\ref{lem:moments}, the
left side of \eqref{eq:near} is
\(\ll\sum_b W_b^2\ll R^{2\beta}(Y/R)^\Delta\).
\end{proof}

\section{Sampling near rational points}\label{sec:sampling}

We give two sampling estimates in the spirit of
\cite[Lemmas~10.6 and 10.7]{May}. The grid points are \(x=a/Z\),
\(0\le a<Z\). All distances to centres are measured on the circle.
Implicit constants in the radii below are fixed. A block of size \(R\)
means \(\log_9 R\) consecutive places in the product
\eqref{eq:mask}. In particular, the last block of size \(E\mid Z\)
has value \(F_E(a/E)\). On an arc of length \(O(E/Z)\) each residue
\(a\bmod E\) occurs \(O(1)\) times.

\begin{lem}[Separated centres]\label{lem:space}
Suppose that the centres \(y\) have mutual separation \(\gg 1/W\)
with \(W\ge1\). For \(1\le E\le Z\),
\begin{equation}\label{eq:space}
 \sum_y\ \sum_{\norm{x-y}\ll E/Z}F_Z(x)
 \ll (WE)^\beta+WE Z^{\beta-1}.
\end{equation}
\end{lem}
\begin{proof}
Round \(E\) up to a power of \(9\) and take \(R\) the largest power of
\(9\) at most \(\min(W,Z/E)\). Retain the first \(R\)-block and the
last \(E\)-block in \eqref{eq:factor}. As \(E/Z\le1/R\), at most
\(O(1+W/R)\) centres can contribute to any first cell. For a fixed
centre the last block contributes \(O(E^\beta)\). Summation over the
first cells gives \(O((1+W/R)(RE)^\beta)\). The two possible choices
of scale for \(R\) yield \eqref{eq:space}.
\end{proof}

We will need additional saving when the part of the denominator
coprime to \(3\) is small. Write \(d=3^i\), \(i\ge0\), and let \(D\)
be the smallest power of \(9\) at least \(d\). Thus \(D/d\) is \(1\)
or \(3\). Let \(H,E\) be powers of \(9\) at least \(1\).

\begin{lem}[Denominators with a fixed power of \(3\)]\label{lem:refined}
If \(DEH^4\le Z\), then
\begin{equation}\label{eq:refined}
 \sum_{\substack{H/9<l\le H\\3\nmid l}}
 \ \sum_{\substack{j\bmod dl\\(j,dl)=1}}
 \ \sum_{\norm{x-j/(dl)}\ll E/Z}F_Z(x)
 \ll (DE)^\beta H^{2\Delta}\le (DEH)^\beta .
\end{equation}
\end{lem}
\begin{proof}
Put \(V=H^2\) and use consecutive blocks of sizes
\[
                  D,\quad V,\quad V,\quad Z/(DEV^2),\quad E.
\]
Drop the fourth factor and bound the product of the two \(V\)-factors
by half the sum of their squares. In each of the resulting sums the
squared factor is evaluated at \(Dwx\), with \(w=1\) or \(V\). Its distance modulo one from
\((D/d)wj/l\) is \(O(DwE/Z)=O(1/V)\).

The multiplier \((D/d)w\) is a power of \(3\) and so permutes the
reduced residues modulo \(l\). As \(l\) and \(j\bmod l\) vary, the
resulting distinct reduced fractions have spacing at least \(1/H^2\).
A given \(V\)-cell therefore permits only \(O(1)\) choices of
\((l,j\bmod l)\). For such a choice the possible centres \(j/(dl)\)
are spaced \(1/d\) apart, giving \(O(1)\) choices per \(D\)-cell.
For a fixed centre each last \(E\)-cell permits \(O(1)\) grid points.
This also handles \(l=1\). Summing the cell maxima in these three
indices gives \(O(D^\beta V^\Delta E^\beta)\) by
Lemma~\ref{lem:moments}. Since \(2\Delta<\beta\), the claim follows.
\end{proof}

\section{The Type I estimate}\label{sec:typeI}

\begin{proof}[Proof of Proposition~\ref{prop:I}]
For each pair \(h,d\), choose an integer \(r\) nearest to \(hd/X\)
and reduce \(r/d=b/q\). Writing \(h/X=b/q+\eta\) we have \(q\mid d\)
and \(d|\eta|=\norm{hd/X}\). A geometric progression gives
\[
 \max_{0\le t\le X/d}\left|\sum_{1\le m\le t}e(-hdm/X)\right|
 \ll \min(X/d,\norm{hd/X}^{-1})
 \ll\frac{X}{d(1+X|\eta|)}.
\]
The reciprocal of zero in a minimum is interpreted as \(+\infty\).

Group \(q\asymp Q\) and \(1+X|\eta|\asymp E\) into geometric
ranges with lower endpoints at least \(1\). For fixed \(q\) summing
\(1/d\) over its multiples costs \(O(L/Q)\). Distinct reduced fractions
in this range are separated by \(\gg Q^{-2}\). Applying
Lemma~\ref{lem:space} with \(W\asymp Q^2\), the contribution of a
range to \eqref{eq:I} is
\begin{align*}
 &\ll \frac{L}{QE}\big\{(Q^2E)^\beta+Q^2E X^{\beta-1}\big\}\\
 &\ll L\big\{Q^{-0.270}E^{-0.635}+QX^{-0.635}\big\}\\
 &\ll L\big\{P^{-0.270}+X^{-0.001}\big\}.
\end{align*}
Indeed, \(\max(Q,E)\gg P\) on the minor arcs and \(Q\le X^{0.634}\)
if \(Q\) is the lower endpoint. The \(O(L^2)\) ranges are admissible
as soon as \(0.270C>A+4\).
\end{proof}

\section{Projected fractions and the shortest block}\label{sec:bottom}

We turn to Proposition~\ref{prop:II}. Keep \(N,M,T\) as there and put
\[
 \theta=\frac{\log N}{\log X},\qquad
 \tfrac12\le\theta\le0.683,\qquad M=X^{1-\theta}.
\]
For a power \(B\) of \(9\) dividing \(X\), set
\begin{equation}\label{eq:BY}
 Y=X/B,\qquad J=N/B=Y/M,\qquad \rho=B^{-\delta}=\#\A(B)/B .
\end{equation}
In Sections~\ref{sec:bottom}--\ref{sec:finish} we take
\(B=9^{\lfloor sk\rfloor}\), where
\begin{equation}\label{eq:rangeB}
 0.140\le s\le\theta-0.060 .
\end{equation}
In particular \(J\ge X^{0.060}\), \(Y\ge X^{0.377}\) and
\(M\ge X^{0.317}\). Define
\[
 Q_*=X^{0.056},\qquad Z_*=X^{0.170}.
\]
A residue \(a\bmod Y\) belongs to \(\PP_B\) if for some integer
\(1\le q\le Q_*\) we have
\begin{equation}\label{eq:small}
                       Y\norm{qa/Y}\le Z_* .
\end{equation}
We lift this set to the original frequencies by putting
\[
 \HH_B=\{0\le h<X\mid [h]_Y\in\PP_B\}.
\]

\begin{lem}[Nesting and mass]\label{lem:project}
If \(B\mid B'\) are two of the allowed powers then
\(\M\subseteq\HH_B\subseteq\HH_{B'}\) for large \(X\). Moreover
\begin{equation}\label{eq:mass}
                \sum_{a\in\PP_B}F_Y(a/Y)\ll L^2 Z_*^\beta .
\end{equation}
\end{lem}
\begin{proof}
The quantity on the left of \eqref{eq:small} is the distance from
\(qh\) to \(Y\Z\) for every lift \(h\) of \(a\). On replacing \(Y\)
by a divisor this distance can only decrease. For \(h\in\M\), the
distance to \(X\Z\) is at most \(qP\le P^2\) for the denominator in
\eqref{eq:arcs}. This proves the inclusions.

To prove the bound, reduce the approximating fraction in
\eqref{eq:small}. The reduced denominator \(q_1\le Q_*\) and the
error is at most \(Z_*/(q_1Y)\). Write \(q_1=dl\), where \(d\)
is a power of \(3\) and \(3\nmid l\). For each fixed \(d\), group
\(H/9<l\le H\) with \(H\) a power of \(9\). Choose \(D\) as in
Lemma~\ref{lem:refined} and \(E\asymp Z_*/(dH)\) by rounding upwards.
For large \(X\) this ratio exceeds \(1\), since \(dH\le9Q_*\).
Then \(DEH\asymp Z_*\), and
\[
 DEH^4\ll Z_*Q_*^3=X^{0.338}\le Y
\]
with a power to spare. Thus Lemma~\ref{lem:refined} gives
\(O(Z_*^\beta)\) per group. Summing over \(O(L^2)\) choices of
\(d,H\) proves \eqref{eq:mass}.
\end{proof}

We shall handle the shortest block by an ordinary bilinear estimate,
before summing any low digits. We include the proof to keep track of the
dependence on the distance to the approximating fraction.

\begin{lem}[A bilinear estimate near a fraction]\label{lem:frac}
Let \(h/X=b/q+\eta\pmod1\), with \((b,q)=1\), and write
\(E_0=1+X|\eta|\). If \(qE_0\le M/4\), then
\begin{equation}\label{eq:frac}
                    |T(h)|^2\ll \frac{X^2 L}{qE_0}.
\end{equation}
\end{lem}
\begin{proof}
Cauchy--Schwarz in \(m\), followed by expansion and a geometric sum
over \(I_n\cap I_{n'}\), gives
\[
 |T(h)|^2\ll X\sum_{|v|\le N}\min(M,\norm{vh/X}^{-1}).
\]
Since \(qN|\eta|\le qE_0/M\le1/4\), for \(q\nmid v\) we have
\(\norm{vh/X}\ge(3/4)\norm{vb/q}\). Summing over consecutive blocks
of \(q\) integers gives \(O((N+q)\log(2q))=O(NL)\) for these terms.

For \(v=qt\ne0\) we have \(\norm{vh/X}=|qt\eta|\). If
\(X|\eta|\le1\), the trivial bound is \(O(MN/q)\) for their sum.
Otherwise the sum is \(O(L/(q|\eta|))\). Both are
\(O(XL/(qE_0))\). The term \(v=0\) costs \(M\), also admissible
since \(qE_0\le M\le N\). This proves \eqref{eq:frac}.
\end{proof}

\begin{lem}[The shortest block]\label{lem:bottom}
Put \(B_0=9^{\lfloor0.140k\rfloor}\). For \(C\) sufficiently large
in terms of \(A\),
\begin{equation}\label{eq:bottom}
 \frac1X\sum_{h\in\HH_{B_0}\cap\mi}F_X(h/X)|T(h)|\ll_A L^{-A}.
\end{equation}
\end{lem}
\begin{proof}
Write \(Y_0=X/B_0\). The membership condition gives
\(|qh-jY_0|\le Z_*\) for some \(j\in\Z\), \(1\le q\le Q_*\).
Thus \(h/X\) lies within \(Z_*/(qX)\) of \(j/(B_0q)\). On reducing
this latter fraction, write \(h/X=b'/q'+\eta\) and \(q'=dl\) as
above. The part \(l\) coprime to \(3\) divides \(q\), and with
\(E_0=1+X|\eta|\) we have
\begin{equation}\label{eq:bottomrange}
    P<q'E_0\le B_0(q+Z_*)\ll X^{0.310}.
\end{equation}
The lower inequality follows from \(h\in\mi\). The upper inequality
allows Lemma~\ref{lem:frac} since \(M\ge X^{0.317}\).

Group the frequencies by \(d\), \(H/9<l\le H\) and \(E/9<E_0\le E\),
with \(H,E\) powers of \(9\). We have \(DEH\asymp q'E_0\) and
\(DEH^4\ll X^{0.310}Q_*^3=X^{0.478}\). Hence by
Lemmas~\ref{lem:refined} and~\ref{lem:frac} a group contributes
\[
 \ll L^{1/2}(DEH)^{\beta-1/2}
 \ll L^{1/2}P^{-0.135}
\]
to \eqref{eq:bottom}. Summing over \(O(L^3)\) groups completes the
proof, for example when \(0.135C>A+4\).
\end{proof}

\section{Summing over the low digits}\label{sec:low}

For the remaining frequencies we use complete sets of lifts. For
\(\U\subseteq\{0,\ldots,Y-1\}\) put
\begin{equation}\label{eq:sigma}
 \Sigma_B(\U)=\frac1X\sum_{a\in\U}\sum_{t=0}^{B-1}
           s_X((a+tY)/X)T(a+tY),\qquad
 W(\U)=\sum_{a\in\U}F_Y(a/Y).
\end{equation}
We shall only take \(\U\) disjoint from \(\PP_B\), so every lift is
on the minor arcs by Lemma~\ref{lem:project}.

\begin{lem}[Completion]\label{lem:completion}
For \(v\in\Z\) and \(r=[v]_B\),
\begin{equation}\label{eq:completion}
 \sum_{t=0}^{B-1}s_X\left(\frac{a+tY}{X}\right)
 e\left(-\frac{v(a+tY)}{X}\right)
 =\rho^{-1}\one_{\A(B)}(r)s_Y(a/Y)e\left(-\frac{a(v-r)}X\right).
\end{equation}
\end{lem}
\begin{proof}
Factor \(s_X\) as \(s_Bs_Y(B\,\cdot)\). The second factor is
\(s_Y(a/Y)\) by periodicity. Expanding the first and summing over
\(t\bmod B\) selects the unique residue \(r\) if it lies in \(\A(B)\).
The normalising factor is \(B/B^c=\rho^{-1}\).
\end{proof}

\begin{lem}[The congruence after Cauchy--Schwarz]\label{lem:CS}
Write \(F(a)=F_Y(a/Y)\) and
\(K_M(x)=\min(1,(M\norm{x})^{-1})\), with \(K_M(0)=1\).
Then
\begin{align}
 |\Sigma_B(\U)|^2
 &\ll \frac{\tau(B)}{\rho NJ}
  \sum_{a,a'\in\U} F(a)F(a')
  \sum_{\substack{1\le n,n'\le N\\ n\equiv n'\pmod B}}
        K_M\left(\frac{na-n'a'}X\right). \label{eq:CS}
\end{align}
\end{lem}
\begin{proof}
Apply \eqref{eq:completion} with \(v=nm\), and group the \(n\)'s by
\(z=[n]_B\), so \(r=[mz]_B\). Apart from the factor \(1/(\rho X)\)
the result is
\[
 \sum_{m\le9M}\sum_{z\bmod B}\gamma_m\one_{\A(B)}(r)
 \sum_{\substack{n\le N,\ [n]_B=z\\m\in I_n}}\alpha_n
 \sum_{a\in\U}s_Y(a/Y)e(-anm/X)e(ar/X).
\]
The final phase involves both \(a\) and \(r\). We separate them by
\begin{equation}\label{eq:sep}
 e(xy)=1+2\pi i\int_0^1 x e(xt)\one_{t<y}\,\dd t,
 \qquad x=a/Y,\quad y=r/B .
\end{equation}
For the constant term and for each \(t\) we obtain two additional
weights of modulus at most \(1\), one depending only on \(a\), the
other only on \((m,z)\). The triangle inequality for the integral
costs an absolute constant.

Apply Cauchy--Schwarz in \((m,z)\). The squared norm of the outside
coefficients is bounded by
\begin{align*}
 \sum_{m\le9M}\sum_{z\bmod B}\one_{\A(B)}([mz]_B)
 &\le \#\A(B)\sum_{m\le9M}(m,B)\\
 &\le 9M\rho B\sum_{d\mid B}\frac{\varphi(d)}d
 \le 9M\rho B\tau(B).
\end{align*}
Indeed, any image under multiplication by \(m\) has at most \((m,B)\)
preimages and \((m,B)=\sum_{d\mid(m,B)}\varphi(d)\).

In the second norm we sum over all \((m,z)\). Expanding the square
forces \(n\equiv n'\pmod B\), and then the sum over \(m\) is a
geometric sum on \(I_n\cap I_{n'}\). Its modulus is
\(\ll M K_M((na-n'a')/X)\). The normalisation is
\[
 \frac{M\rho B\tau(B)}{(\rho X)^2}\,M
      =\frac{\tau(B)}{\rho NJ}.
\]
This proves the lemma. The bound \(\tau(B)=1+2\log_9 B\ll L\)
will suffice.
\end{proof}

\section{Counting pairs of frequencies}\label{sec:pairs}

We give details of the estimate which permits the use of the weaker
first moment common to all seven digits. The variable in the long
interval is \(n\). Its variation bounds the number of near-integer
values of the phase. The auxiliary variable \(v=(n-n')/B\) is then
used only for the part of this bound which is large when \(a,a'\)
are close.

\begin{lem}[Variation in \(n\)]\label{lem:variation}
Let \(d=a-a'\), \(v\in\Z\), \(1\le E\le 2M\) and
\(D\le\max(E,|d|)<2D\), with \(D\ge1\). Then
\begin{align}
 &\frac1{NE}\#\left\{1\le n\le N\ \bigg|\
       \norm{\frac{nd}{X}+\frac{va'}Y}\le\frac{E}{M}\right\}
       \notag\\
 &\hspace{18mm}\ll \frac1M+\frac1B+
             \frac1D\one_{\norm{va'/Y}\le4D/M}. \label{eq:variation}
\end{align}
\end{lem}
\begin{proof}
The existence of any such \(n\) implies
\(\norm{va'/Y}\le (E+|d|)/M\le4D/M\). If \(|d|\le E\),
the trivial count \(N\) suffices, since \(E\asymp D\). This covers
\(d=0\).

Suppose \(|d|>E\). As \(n\) runs through the interval, the real phase
moves monotonically over a distance at most \(|d|/M\). There are
\(O(1+|d|/M)\) integers within distance \(E/M\) of its range.
For each such integer there are \(O(1+EX/(M|d|))\) choices of \(n\).
Multiplication and division by \(NE\) give
\[
 \ll \frac1{NE}+\frac{|d|}{XE}+\frac1{|d|}+\frac1M .
\]
Here \(N\ge M\), \(|d|<Y=X/B\), and \(|d|\asymp D\).
Restoring the necessary condition in the third term gives
\eqref{eq:variation}.
\end{proof}

\begin{lem}[Variation in \(v\)]\label{lem:v}
If \(a'\notin\PP_B\) and \(D\ge1\), then
\begin{equation}\label{eq:v}
 \frac1J\#\{v\in\Z\mid |v|\le J,\ \norm{va'/Y}\le4D/M\}
 \ll\min\left(1,\frac1{Q_*}+\frac D{Z_*}\right).
\end{equation}
\end{lem}
\begin{proof}
Set \(R=\lceil Y/Z_*\rceil\). Dirichlet approximation gives a
reduced fraction \(b/q\) with \(1\le q\le R\) and
\(|a'/Y-b/q|\le1/(qR)\). Since \(Y\norm{qa'/Y}\le Y/R\le Z_*\),
we must have \(q>Q_*\).

In any block \(v=v_0+t\) of length \(q\), the points \(va'/Y\) are
within \(1/R\le1/q\) of \(v_0a'/Y+tb/q\) modulo \(1\). These
comparison points form a translated grid of spacing \(1/q\).
Thus at most \(O(1+qD/M)\) points in the block can be counted.
Including the two incomplete ends, the left side of \eqref{eq:v} is
\[
 \ll\frac{(1+J/q)(1+qD/M)}{J}
 \ll \frac1J+\frac1q+\frac D M+\frac{qD}{MJ}
 \ll \frac1{Q_*}+\frac D{Z_*}.
\]
In the last step we used \(J\ge X^{0.060}>Q_*\),
\(M\ge X^{0.317}>Z_*\), \(MJ=Y\) and \(q\le R\le2Y/Z_*\).
The trivial bound gives the other alternative.
\end{proof}

\begin{prop}[Estimate on a set of complete lifts]\label{prop:lifts}
For all the choices of \(B\) in \eqref{eq:rangeB} and every
\(\U\) disjoint from \(\PP_B\),
\begin{equation}\label{eq:lifts}
 |\Sigma_B(\U)|^2
 \ll L^3\left\{\rho^{-1}(M^{-1}+B^{-1})W(\U)^2
                      +X^{-0.00108}\right\}.
\end{equation}
\end{prop}
\begin{proof}
For powers of two \(E\) between \(1\) and \(2M\) we have
\[
 K_M(x)\ll\sum_E E^{-1}\one_{\norm{x}\le E/M}.
\]
Indeed the first admissible \(E\) is at most twice
\(\max(1,M\norm{x})\). In \eqref{eq:CS} put \(n'=n-Bv\), so
\(|v|\le J\). After imposing the distance condition we may discard
\(1\le n-Bv\le N\) in an upper bound. The phase becomes
\begin{equation}\label{eq:phase}
 \frac{na-n'a'}{X}=\frac{n(a-a')}{X}+\frac{va'}Y.
\end{equation}
For fixed \(E\) group pairs by the power of two \(D\) satisfying
\(D\le\max(E,|a-a'|)<2D\). Then \(1\le D\ll Y\).
Lemmas~\ref{lem:variation} and~\ref{lem:v} show that for each pair
the sum over \(n,v\), divided by \(NJE\), is
\[
 \ll \frac1M+\frac1B+
       \frac1D\min\left(1,X^{-0.056}+D X^{-0.170}\right).
\]
The first two terms give the stated contribution involving \(W(\U)^2\).
For the last term enlarge the set of pairs to all \(|a-a'|\le 2D\)
and use Lemma~\ref{lem:near}. With the factor \(\rho^{-1}\), its
contribution at fixed \(E,D\), before \(\tau(B)\), is
\begin{align}
 &\ll \rho^{-1}Y^\Delta D^{2\beta-\Delta-1}
     \min(1,X^{-0.056}+D X^{-0.170})\notag\\
 &\le X^{0.054}D^{-0.324}
     \min(1,X^{-0.056}+D X^{-0.170}).\label{eq:pairbudget}
\end{align}
Here \(B^\delta Y^\Delta\le X^\Delta\). For \(D\le X^{0.170}\)
the two contributions are at most
\[
 X^{-0.002}D^{-0.324}\le X^{-0.002},\qquad
 X^{0.054-0.170}D^{0.676}\le X^{-0.00108}.
\]
For \(D>X^{0.170}\), using \(1\) in the minimum gives the same
second bound, since \(0.170\cdot0.324-0.054=0.00108\).
There are \(O(L^2)\) choices of \(E,D\) and \(\tau(B)\ll L\),
which proves \eqref{eq:lifts}.
\end{proof}

\section{Completion of the Type II estimate}\label{sec:finish}

Choose real numbers \(s_0<\cdots<s_t\) starting at \(0.140\) and
ending at \(\theta-0.060\), with consecutive differences at most
\(0.005\). For example, take steps of \(0.005\) and shorten the last
step if necessary. This gives \(t\le97\). Put
\[
 B_i=9^{\lfloor s_i k\rfloor},\qquad Y_i=X/B_i.
\]
Repeated powers, if any, give empty differences. In particular,
\begin{equation}\label{eq:step}
 B_i\mid B_{i+1},\qquad
 Y_{i+1}\mid Y_i,\qquad B_{i+1}/B_i\le9X^{0.005}.
\end{equation}

\begin{lem}[The intermediate sets]\label{lem:inter}
For \(0\le i<t\) define
\[
 \U_i=\{0\le a<Y_i\mid a\notin\PP_{B_i},\
                        [a]_{Y_{i+1}}\in\PP_{B_{i+1}}\}.
\]
The set \(\HH_{B_{i+1}}\setminus\HH_{B_i}\) consists precisely
of all lifts of \(\U_i\) modulo \(Y_i\), and
\begin{equation}\label{eq:weightmid}
      W(\U_i)\ll L^2 X^{0.175\beta}.
\end{equation}
\end{lem}
\begin{proof}
The divisibility in \eqref{eq:step} shows that membership in either
set is determined by \(a=[h]_{Y_i}\). Put \(R=Y_i/Y_{i+1}\).
For fixed \(a'<Y_{i+1}\) the possible \(a\)'s are \(a'+lY_{i+1}\)
with \(0\le l<R\). By \eqref{eq:factor},
\[
 F_{Y_i}(a/Y_i)
 =F_R\left(\frac{l+a'/Y_{i+1}}{R}\right)
                 F_{Y_{i+1}}(a'/Y_{i+1}).
\]
The sum of the first factors is \(\ll R^\beta\) by
Lemma~\ref{lem:moments}. Dropping the exclusion from \(\PP_{B_i}\)
only in this mass bound, we find
\[
 W(\U_i)\ll R^\beta\sum_{a'\in\PP_{B_{i+1}}}F_{Y_{i+1}}(a'/Y_{i+1})
 \ll L^2(RZ_*)^\beta\ll L^2 X^{0.175\beta}
\]
by Lemma~\ref{lem:project} and \eqref{eq:step}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:II}]
By nesting, the minor arcs are the disjoint union
\begin{equation}\label{eq:partition}
 (\HH_{B_0}\cap\mi)\ \dot\cup\
 \bigcup_{0\le i<t}(\HH_{B_{i+1}}\setminus\HH_{B_i})
 \ \dot\cup\ \HH_{B_t}^{\,\mathrm c}.
\end{equation}
The first set was treated in Lemma~\ref{lem:bottom}. Every other
set is a union of complete lifts at the indicated scale. In particular
we never remove individual major-arc frequencies from a completed sum.

For an intermediate set apply Proposition~\ref{prop:lifts} with
\(B=B_i\) and \(\U=\U_i\). By Lemma~\ref{lem:inter}, the terms
containing \(B^{-1}\) and \(M^{-1}\), respectively, are bounded
before the common \(L^3\) by
\begin{align*}
 \rho^{-1}B^{-1}W(\U_i)^2
 &\ll L^4 X^{-(1-\Delta)0.140+2\beta\cdot0.175}
       = L^4 X^{-0.00469},\\
 \rho^{-1}M^{-1}W(\U_i)^2
 &\ll L^4 X^{\Delta\cdot0.623-0.317+2\beta\cdot0.175}
       \ll L^4 X^{-0.15}.
\end{align*}
For the final set put \(B=B_t\), \(s=\theta-0.060\), and take all
\(a\notin\PP_B\). Now \(W(\U)\ll Y^\beta\) by
Lemma~\ref{lem:moments}. The two terms together are
\[
 \ll X^{\Delta s+2\beta(1-s)-\min(s,1-\theta)} .
\]
Both affine functions \(\Delta s+2\beta(1-s)-s\) and
\(\Delta s+2\beta(1-s)-(1-\theta)\) are negative at the endpoints.
The table records their negatives, so the smaller entry measures
the available saving.
\[
 \begin{array}{cccc}
 \toprule
 \theta&s&s-\Delta s-2\beta(1-s)&1-\theta-\Delta s-2\beta(1-s)\\
 \midrule
 0.500&0.440&0.007440&0.067440\\
 0.683&0.623&0.314148&0.008148\\
 \bottomrule
 \end{array}
\]
Thus each completed set contributes
\(O(L^{7/2}X^{-0.00054})\) after taking the square root in
\eqref{eq:lifts}. Rounding the powers of \(9\) changes the bounds
only by absolute factors. Summing over the bounded number of sets
in \eqref{eq:partition} and using \eqref{eq:bottom} proves
\eqref{eq:II}. This completes the proposed argument.
\end{proof}

\section{Checks on the seven omissions}\label{sec:checks}

\subsection{What transfers from the middle digit.}
Let \(P_d(z)=\sum_{0\le j\le8,\ j\ne d}z^j\).
Then \(P_{8-d}(z)=z^8P_d(z^{-1})\), so the two masks agree on
taking absolute values on the unit circle. In the central case
\(P_4(z)=(1+z)(1+z^2)(1+z^5)\), giving the additional check
\(f(t)=|\cos(\pi t)\cos(2\pi t)\cos(5\pi t)|\).
For the other digits we use the complex polynomial directly.

Karwatowski \cite[\S\S3 and 6]{Nine} uses exponents \(0.3219\) and
\(0.14355\) at orders \(1\) and \(3/2\) for the endpoint digits.
His condition for the indicated extension at a general order \(p\) is
\[
 g(p)<\frac{1+c/2}{5}(2-p),\qquad 3/2\le p<2.
\]
At order \(3/2\) the threshold is \(0.147319\ldots\). Put
\(H_j(p)=\sum_{r<9^j}F_{9^j}(r/9^j)^p\). The following numbers are
rounded values of \(\log_9(\lambda)\) for the matrix comparisons
in Appendix~\ref{sec:certificate}. The underlying comparisons there
use integers.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Omitted digit & Order \(1\), upper & Order \(3/2\), lower
 & Order \(3/2\), upper\\
\midrule
\(1,7\)&0.354005&0.153182&0.153304\\
\(2,6\)&0.360616&0.156309&0.156426\\
\(3,5\)&0.364452&0.157571&0.157690\\
\(4\)  &0.343581&0.152825&0.152981\\
\bottomrule
\end{tabular}\par\smallskip
{\small Table 1. Comparison exponents for the four distinct masks.}
\end{center}

In every case \(H_j(3/2)\gg(9^j)^{0.1528}\). In particular the
endpoint threshold at this order fails. More specifically, an upper
bound \(O((9^j)^{0.153})\) holds for \(4\) and fails for each other
interior digit, including \(1\) and \(7\).
Our argument uses only the first column of Table~1 and the analytic
second-moment estimate. The narrowest first-moment case is \(3,5\).

\subsection{Checks on the ranges.}
The following are the inequalities in which a slight increase of an
exponent could invalidate the proof. The entries are differences of
rational numbers. Positive values give the indicated room in the
exponent before factors of \(\log X\).
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Use & Difference & Value\\
\midrule
Type I & \(1-\beta-2u\)&0.00100\\
Projection & \(0.377-0.170-3\cdot0.056\)&0.03900\\
Shortest block & \(u-0.140-0.170\)&0.00700\\
Long variable & \(0.060-0.056\)&0.00400\\
Close pairs & \(0.056-\Delta\)&0.00200\\
Transition in \eqref{eq:pairbudget}
  & \(0.170(1-2\beta+\Delta)-\Delta\)&0.00108\\
Intermediate blocks & \(0.140(1-\Delta)-0.350\beta\)&0.00469\\
Final block & Minimum in Section~\ref{sec:finish}&0.00744\\
\bottomrule
\end{tabular}\par\smallskip
{\small Table 2. Exponent differences at the limiting parameter values.}
\end{center}

There are two further consistency tests. For \(X=9^5\) we form
\(\HH_B\) explicitly for \(B=9,81,729,6561\), replacing
\((Q_*,Z_*)\) by each of \((2,2),(3,4),(5,7),(7,12)\). In all four
tests the differences are exactly the complete sets of lifts in
Lemma~\ref{lem:inter}. For the first test the successive cardinalities,
including the first set and final complement, are
\(63,504,4536,40824,13122\), which sum to \(59049\).

For \(X=9^3\), every \(a_0\), \(B=9,81\), \(0\le v<X\) and
\(0\le a<X/B\), direct complex summation tests \eqref{eq:completion}
on \(459270\) inputs. The maximum absolute discrepancy in the run
reported here was less than \(5\cdot10^{-15}\). This floating-point
test is separate from the rational inequalities and the proof by
orthogonality.

\subsection{Prime counts.}
For each column of Table~3 only the indicated digit is forbidden.
The entries count primes below \(9^k\), including shorter expansions.
We computed them in two orders. First, sieve all integers below \(9^8\)
and read the base-nine digits of every prime. Second, generate admissible strings for each omission by joining two shorter
blocks. Test the resulting integers with a separate sieve of the odd
numbers, treating \(2\) separately. Both procedures agree on all
\(56\) entries.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4.7pt}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
\(k\backslash a_0\)&\(1\)&\(2\)&\(3\)&\(4\)&\(5\)&\(6\)&\(7\)\\
\midrule
1&4&3&3&4&3&4&3\\
2&16&16&19&16&16&20&16\\
3&84&82&99&90&87&107&82\\
4&487&496&590&508&496&612&502\\
5&3084&3095&3714&3103&3100&3802&3139\\
6&20125&20280&24469&20347&20425&24661&20592\\
7&136256&137139&164951&138169&138406&166266&138834\\
8&945297&950259&1143897&955776&956527&1151542&960745\\
\midrule
\(\kappa_{a_0}\)&\(15/16\)&\(15/16\)&\(9/8\)&\(15/16\)&\(15/16\)&\(9/8\)&\(15/16\)\\
\bottomrule
\end{tabular}
\endgroup\par\smallskip
{\small Table 3. Exact values of \(\pi_{a_0}(9^k)\) and the local factors.}
\end{center}

For example, the reflected omissions \(2\) and \(6\) have identical
Fourier moduli but give \(950259\) and \(1151542\) primes below
\(43046721\). This illustrates why the local factors must be calculated
before passing to absolute values. Agreement of finite counts cannot
settle an asymptotic statement.

\subsection{Primes of a prescribed length.}
The proposed formula gives a more specific prediction than infinitude.
A string of length exactly \(k\) has seven choices for its leading
digit and eight at every subsequent place. Subtracting \eqref{eq:prime}
at successive powers of \(9\) gives
\begin{align*}
 \pi_{a_0}(9^k)-\pi_{a_0}(9^{k-1})
 &=\frac{\kappa_{a_0}}{\log9}
   \left(\frac{8^k}{k}-\frac{8^{k-1}}{k-1}\right)
             +O\left(\frac{8^k}{k^2}\right)\\
 &=\kappa_{a_0}\frac{7\cdot8^{k-1}}{k\log9}
             +O\left(\frac{8^k}{k^2}\right).
\end{align*}
In particular the proposed argument predicts such primes at every
sufficiently large length. As a finite example, for omission \(6\)
there are \(1151542-166266=985276\) primes having exactly eight
base-nine digits.

One may also define \(\pi_{a_0}(x)\) for arbitrary real \(x\) by
counting primes \(p<x\) with the same omission. For \(9^k\le x<9^{k+1}\)
monotonicity and \eqref{eq:prime} would give
\(\pi_{a_0}(x)\asymp x^c/\log x\). The asymptotic formula stated in
Proposed Theorem~\ref{thm:main} is restricted to complete powers of nine.

\appendix
\section{Integer certificates for the digital moments}\label{sec:certificate}

We describe the precise computation supporting Lemma~\ref{lem:moments}
and Table~1. Set \(m_0=6561\), \(n_0=9m_0=59049\) and \(S=10^9\).
We rotate the digit polynomial to reduce the largest frequency,
\begin{equation}\label{eq:maskreal}
 g_d(t)=\frac{1+2\sum_{j=1}^4\cos(2\pi jt)-e((d-4)t)}8,
 \qquad f(t)=|g_{a_0}(t)|.
\end{equation}
Each component of \(g_d\) has second derivative bounded in modulus
by \((8\pi)^2<640\), since it is the average of eight exponentials
of frequencies at most \(4\) in modulus. The error of linear
interpolation in a branch interval of length \(1/n_0\) is at most
\(80/n_0^2\) for each component.

\subsection{Enclosure of the branch weights.}
At the endpoints it suffices, by symmetry, to evaluate
\(\cos(\pi i/(2n_0))\), \(0\le i\le n_0\). Twelve alternating terms
and the first omitted term for each arctangent in Machin's identity
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
certify \(|\pi-31415926536/10^{10}|<1/S\). The cosine polynomial
through degree \(14\) has remainder at most \((8/5)^{16}/16!<1/S\)
on this range. The seven nonconstant terms are truncated individually
in units of \(1/S\). The resulting error per cosine, including the
angle error, is below \(9/S\). The real component in
\eqref{eq:maskreal} uses coefficients of total absolute weight at
most \(9/8\) on these cosine values. Thus \(12/S\) suffices for
either component.

Compute the endpoints of \(8Sg_d\) and enlarge the interval between
the two real coordinates, and likewise that between the two imaginary
coordinates, by
\[
                8\big(12+\lceil80S/n_0^2\rceil\big)
\]
in each direction. The minimum and maximum distances of this rectangle
from the origin, divided by \(8\) and rounded outwards, enclose \(Sf\).
The upper value may be capped at \(S\). For order \(3/2\) the scaled
weight associated with an integer \(w\) is \(\sqrt{w^3/S}\), so an
integer square root and an equality test give both directed roundings.

\subsection{The comparison vectors.}
For either direction form the integer matrix \(C_p^\pm=S R_p^\pm\)
of \eqref{eq:matrix}, with upper or lower weights as appropriate. Put
\(v=(C_p^\pm)^6\one\). All its entries are positive. For the upper
matrix take the ceiling of the largest ratio \((C_p^+v)_s/v_s\).
For the lower one take the floor of the smallest ratio
\((C_p^-v)_s/v_s\). The integers \(L_p^\pm\) obtained in this way are
as follows.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Omitted digit&\(L_1^+\)&\(L_{3/2}^-\)&\(L_{3/2}^+\)\\
\midrule
\(1,7\)&2176738145&1400144853&1400519799\\
\(2,6\)&2208588104&1409795863&1410161350\\
\(3,5\)&2227284098&1413712848&1414082407\\
\(4\)&2127449852&1399045589&1399525568\\
\bottomrule
\end{tabular}\par\smallskip
{\small Table 4. Integer multipliers for the upper and lower matrices.}
\end{center}

Thus \(R_p^+v\le(L_p^+/S)v\), and in the lower comparison the
inequality is reversed with \(L_p^-\) and its own vector \(v\).
For any fixed starting point the path products dominate the lower
path bounds, so in particular
\[
 H_j(p)\ge\frac{\min_s v_s}{\max_s v_s}(L_p^-/S)^j .
\]
Upper bounds were proved in Lemma~\ref{lem:moments}. To compare
\(\log_9(L_p^\pm/S)\) with \(b/d\), the program compares the integers
\((L_p^\pm)^d\) and \(9^b S^d\). In particular,
\((L_1^+)^{200}<9^{73}S^{200}\) in every row. This is the only
computer-assisted inequality about a digital moment needed in the
proposed prime estimate.

\clearpage
\section{Verification program}\label{sec:program}

Run \texttt{python3 verify-base9.py} with Python 3.9 or later and
assertions enabled. No external packages or data files are required.
The four listings, in order, form the complete program. The sieve
uses about \(43\) MB for its main array. Only the final check of
\eqref{eq:completion} uses floating-point arithmetic.

\blocktitle{B.1. Exponent inequalities and the cosine grid}
\begingroup\fontsize{9.5}{11.0}\selectfont
\begin{verbatim}
"""Verification for the base-nine thesis. Python 3.9+, no -O."""
from fractions import Fraction as F
from math import factorial, isqrt

M, N, S = 9**4, 9**5, 10**9
P, D = 31415926536, 10**10

def margins():
    b, t, u = F('.365'), F('.054'), F('.317')
    q, z, j = F('.056'), F('.170'), F('.060')
    r, w = F('.140'), F('.005')
    assert 8**500 > 9**473 and 2*t < b
    assert 1-b-2*u == F('.001')
    assert r+z < u and z+3*q < u+j and r+z+3*q < 1
    assert j > q > t and 1-2*b+t == F('.324')
    assert z*(1-2*b+t)-t == F('.00108')
    assert (1-t)*r-2*b*(z+w) == F('.00469')
    assert u-t*(1-u-j)-2*b*(z+w) > F('.15')
    for theta in (F(1, 2), 1-u):
        s = theta-j
        gap = min(s, 1-theta)-t*s-2*b*(1-s)
        assert gap >= F('.00744')

def atan(q):
    a = sum(F((-1)**i, (2*i+1)*q**(2*i+1)) for i in range(12))
    return a, a + F(1, 25*q**25)

def cosines():
    a,b = atan(5)
    c,d = atan(239)
    assert F(P,D)-F(1,S) < 16*a-4*d < 16*b-4*c < F(P,D)+F(1,S)
    assert F(P,2*D) < F(8,5) and 16*b-4*c < F(22,7)
    assert S*F(8,5)**16 < factorial(16)
    grid = []
    for i in range(N+1):
        v = u = S
        w = 1
        for j in range(1,8):
            u *= (P*i)**2
            w *= (2*N*D)**2*(2*j-1)*(2*j)
            v += (-1)**j*(u//w)
        grid.append(v)
    def cos(k):
        k %= 4*N
        k = min(k, 4*N-k)
        return grid[k] if k <= N else -grid[2*N-k]
    return cos
\end{verbatim}
\endgroup

\clearpage
\blocktitle{B.2. Directed bounds and matrix comparisons}
\begingroup\fontsize{9.5}{11.0}\selectfont
\begin{verbatim}
def mask(d, cos):
    pad = 8*(12+(80*S+N*N-1)//(N*N))
    x,y = 8*S,0
    lo,hi = [],[]
    for i in range(1,N+1):
        k = 4*(d-4)*i
        a = S + 2*sum(cos(4*i*j) for j in range(1,5))-cos(k)
        b = -cos(N-k)
        l,r = min(x,a)-pad, max(x,a)+pad
        u,v = min(y,b)-pad, max(y,b)+pad
        lo.append(isqrt(max(0,l,-r)**2+max(0,u,-v)**2)//8)
        m = max(-l,r)**2+max(-u,v)**2
        hi.append(min(S,(isqrt(m-1)+8)//8))
        x,y = a,b
    return lo,hi

def ratio(data, upper, half):
    def power(x):
        if not half:
            return x
        y = isqrt(x**3//S)
        return y+int(upper and y*y*S < x**3)
    w = [power(v) for v in data]
    h = [1]*M
    for _ in range(7):
        old,h = h,[0]*M
        for k in range(N):
            h[k%M] += w[k]*old[k//9]
    assert min(old) > 0
    if upper:
        return max((x+y-1)//y for x,y in zip(h,old))
    return min(x//y for x,y in zip(h,old))

def certificates():
    cos = cosines()
    for d in range(1,5):
        lo,hi = mask(d,cos)
        a = ratio(hi,True,False)
        l = ratio(lo,False,True)
        h = ratio(hi,True,True)
        print('matrix',d,a,l,h)
        assert a**200 < S**200 * 9**73
        assert l**1250 > S**1250 * 9**191
        if d == 4:
            assert h**1000 < S**1000 * 9**153
        else:
            assert l**1000 > S**1000 * 9**153
\end{verbatim}
\endgroup

\clearpage
\blocktitle{B.3. Prime counts and the partition of the frequencies}
\begingroup\fontsize{9.5}{11.0}\selectfont
\begin{verbatim}
EXPECTED = [
    [4,3,3,4,3,4,3],
    [16,16,19,16,16,20,16],
    [84,82,99,90,87,107,82],
    [487,496,590,508,496,612,502],
    [3084,3095,3714,3103,3100,3802,3139],
    [20125,20280,24469,20347,20425,24661,20592],
    [136256,137139,164951,138169,138406,166266,138834],
    [945297,950259,1143897,955776,956527,1151542,960745]
]

def counts():
    n = 9**8
    prime = bytearray([1])*n
    prime[:2] = bytes(2)
    for p in range(2,isqrt(n-1)+1):
        if prime[p]:
            prime[p*p::p] = bytes((n-1-p*p)//p+1)
    total = [0]*7
    p = 2
    for k,row in enumerate(EXPECTED,1):
        while 0 < p < 9**k:
            v,seen = p,0
            while v:
                v,r = divmod(v,9)
                seen |= 1 << r
            for d in range(1,8):
                if not (seen >> d) & 1:
                    total[d-1] += 1
            p = prime.find(b'\x01',p+1)
        print('counts',k,*total)
        assert total == row

def nesting():
    x = 9**5
    ys = [x//b for b in (9,81,729,6561)]
    for q,z in [(2,2),(3,4),(5,7),(7,12)]:
        def small(a,y):
            return any(min(a*t%y,-a*t%y) <= z
                       for t in range(1,q+1))
        sets = [{a for a in range(y) if small(a,y)} for y in ys]
        lifts = [{h for h in range(x) if h%y in s}
                 for y,s in zip(ys,sets)]
        for i in range(3):
            y,r = ys[i:i+2]
            u = [a for a in range(y)
                 if a not in sets[i] and a%r in sets[i+1]]
            full = {a+t for a in u for t in range(0,x,y)}
            assert lifts[i] <= lifts[i+1]
            assert full == lifts[i+1]-lifts[i]
\end{verbatim}
\endgroup

\clearpage
\blocktitle{B.4. Independent count, low-digit check and main routine}
\begingroup\fontsize{9.5}{9.85}\selectfont
\begin{verbatim}
def recount():
    n = 9**8
    ok = bytearray([0,1])*(n//2+1)
    ok[1],ok[2] = 0,1
    for p in range(3,isqrt(n-1)+1,2):
        if ok[p]:
            ok[p*p:n:2*p] = bytes((n-1-p*p)//(2*p)+1)
    for d in range(1,8):
        a = [[0]]
        for j in range(4):
            a.append([9*t+i for t in a[-1] for i in range(9) if i!=d])
        for k,row in enumerate(EXPECTED,1):
            r = k//2
            starts = [t*9**r for t in a[k-r]]
            assert sum(ok[b+t] for b in starts for t in a[r]) == row[d-1]

def completion():
    from cmath import exp, pi
    x = 9**3
    roots = [exp(2j*pi*h/x) for h in range(x)]
    def allowed(y,d):
        a = [0]
        while y > 1:
            a = [9*n+j for n in a for j in range(9) if j != d]
            y //= 9
        return a
    def transform(y,d):
        a = allowed(y,d)
        return [sum(roots[h*n%y*(x//y)] for n in a)/len(a)
                for h in range(y)]
    error,tests = 0,0
    for d in range(1,8):
        s = transform(x,d)
        for b in (9,81):
            y = x//b
            g = transform(y,d)
            good = set(allowed(b,d))
            for v in range(x):
                r = v%b
                w = b/len(good) if r in good else 0
                for a in range(y):
                    lhs = sum(s[h]*roots[-v*h%x]
                              for h in range(a,x,y))
                    rhs = w*g[a]*roots[-a*(v-r)%x]
                    error = max(error,abs(lhs-rhs))
                    tests += 1
    print('completion',tests,error)
    assert tests == 459270 and error < 1e-12

if __name__ == '__main__':
    if not __debug__:
        raise RuntimeError('Run without -O')
    margins()
    certificates()
    counts()
    recount()
    nesting()
    completion()
    print('All finite checks passed.')
\end{verbatim}
\endgroup

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{9}
\setlength{\itemsep}{8pt}
\bibitem{Diss}
F.~Karwatowski,
\emph{Primzahlen mit einer ausgeschlossenen Ziffer}.
Doctoral dissertation, Universit\"at Koblenz--Landau, 2019.
See Chapters~4--6 and 9--13.
\href{https://kola.opus.hbz-nrw.de/frontdoor/index/index/docId/1922}{Repository record 1922}.

\bibitem{General}
F.~Karwatowski,
\emph{Primes with one excluded digit}.
Undated manuscript, 18 pages, Theorem~1.

\bibitem{Nine}
F.~Karwatowski,
\emph{Digits of primes in base \(b=9\)}.
Undated manuscript, 17 pages, Theorem~1 and \S\S3--6.
\href{https://www.math.hhu.de/fileadmin/redaktion/Fakultaeten/Mathematisch-Naturwissenschaftliche_Fakultaet/Mathematik/20_Institut-Lehrstuehle/5_Algebra_und_Zahlentheorie/Karwatowski/Digits_of_primes_in_base_b_9.pdf}{Author's PDF}.

\bibitem{May}
J.~Maynard,
\emph{Primes with restricted digits}.
Invent. Math. \textbf{217} (2019), 127--218.
\href{https://doi.org/10.1007/s00222-019-00865-6}{doi:10.1007/s00222-019-00865-6}.
Numbering follows \href{https://arxiv.org/abs/1604.01041v2}{arXiv:1604.01041v2},
especially \S\S7, 10 and 13.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan,
\emph{Multiplicative Number Theory I. Classical Theory}.
Cambridge Studies in Advanced Mathematics 97, Cambridge University Press,
2007. See Corollary~11.21 for Siegel--Walfisz.

\bibitem{WW}
X.~Wang and Y.~Wang,
\emph{Primes with Restricted Digits: The Asymptotic Formula in Base Ten}.
\href{https://hexagonmath.org/2612.01973v1}{Hexagon 2612.01973v1},
14 December 2026, \S5. The authors identify this version as
AI-generated under their guidance.

\end{thebibliography}
\end{document}